\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{cmap}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},
pdftitle={Singularities are improbable for five Newtonian bodies in dimensions four to seven}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}}
\title{Singularities are improbable for five Newtonian bodies\\ in dimensions four to seven}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 1, 2027}
\begin{document}
\maketitle
\begin{abstract}
In 1984, Barry Simon asked for a proof that almost every orbit of bodies with the Newtonian $1/r$ potential in $\mathbb{R}^d$ lasts for all time when $d=3$.
A preprint submitted by Toru Tanaka proves this for five bodies. We prove the analogue in dimensions four through seven for five bodies of any positive masses.
More generally, for four or more bodies in dimension at least two with potential $1/r^\alpha$ and $0<\alpha<2$, we give an explicit sufficient condition for almost every orbit to be collision-free for all time.
We adapt the preprint's analysis of close encounters and extend its volume bound at nearly fixed angular momentum from two relative position vectors in three dimensions to any number of vectors in dimension two or higher.
The proof assistant Lean checks all three numbered statements, including the title result.

This work has not yet been reviewed by experts. The proofs, the Lean formalization and the text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
The title concerns five bodies with the Newtonian $1/r$ potential in $\mathbb{R}^d$.
This is a standard convention in higher-dimensional $N$-body work (see \href{https://arxiv.org/pdf/2002.00649v1\#page=1}{p.~1} of the preprint by Albouy and Dullin \cite{AD}), and we do not treat the different Gauss-law potential $1/r^{d-2}$ for $d\ge4$.

Our general criterion allows other powers of inverse distance.
Fix positive masses $m_1,\ldots,m_N$ in $\R^d$, $d\ge2$. For positions $q_i$ and momenta $p_i$ write $r_{ij}=|q_i-q_j|$. On the set of distinct positions consider the Hamiltonian
\[
 H=\sum_i\frac{|p_i|^2}{2m_i}-\sum_{i<j}m_i m_j r_{ij}^{-\alpha},
 \qquad 0<\alpha<2 .
\]
The Newtonian case is $\alpha=1$. Global means that the classical solution exists without collision for all real times. We use Lebesgue measure on the full phase space. A singularity is a finite time at which the solution ends, in a collision or an escape to infinity. Following Quaschner \cite[Section~1]{Q}, we call singularities improbable when the initial states leading to one have measure zero. Equivalently, almost every initial state gives a global solution.

Put $\sigma=2/\alpha$ and $E_k=\sum_{j=1}^k\min(j,d)$ for integers $k\ge0$. For $N\ge4$, $d\ge2$ and $0<\alpha<2$, set $m=N-3$, $g=\min(m+1,d)$ and
\begin{align*}
 e_1&=2E_m-(\sigma-1)(2d-1),\\
 e_2&=2E_m-(\sigma-1)d-2\sigma+\alpha,\\
 e_3&=2E_m-(\sigma-1)d-2\sigma-\alpha-6+2g .
\end{align*}
These exponents give the powers of a speed parameter $v$ in our bounds on the volume of initial states leading to close encounters at three distance scales.
\begin{theorem}\label{thm:main}
For every choice of the masses, if $N\ge4$ and $\max(e_1,e_2,e_3)<0$, almost every initial state gives a global solution.
\end{theorem}

For five Newtonian bodies in $d\ge3$, the exponents are $7-2d$, $3-d$ and $1-d$. All three are negative exactly when $d\ge4$.

\begin{corollary}\label{cor:five}
For any positive masses almost every initial state gives a global solution for five Newtonian bodies in every dimension $d\ge4$, for four Newtonian bodies in every dimension $d\ge2$, and in dimension three for five bodies with $0<\alpha<10/11$ and for six bodies with $0<\alpha<10/17$.
\end{corollary}
\begin{proof}
Lean checks all four cases of this corollary.
For $N=5$, $\alpha=1$ and $d\ge4$, Theorem~\ref{thm:main} applies because the exponents $7-2d$, $3-d$ and $1-d$ are all negative. For four Newtonian bodies the exponents $3-2d,-1-d,-5-d$ are negative in every dimension $d\ge2$. In dimension three $E_m$ is $3$ for five bodies and $6$ for six, and $e_1$ vanishes at $\alpha=10/11$ and $\alpha=10/17$ respectively, while $e_2,e_3$ are negative there. Each exponent increases strictly from $-\infty$ on $(0,2)$, so all three are negative below these values. For $e_3$ this follows from $e_3'=2(d+2)/\alpha^2-1>0$.
\end{proof}

For five Newtonian bodies, the preprint submitted by Toru Tanaka \cite[Theorem~1.1]{T} treats dimension three, and OpenAI \cite[Theorem~1.1]{O} reports the result in dimensions two and three. Corollary~\ref{cor:five} covers every $d\ge4$, with no upper limit.
The title highlights dimensions four through seven because Alagappan \cite[item~13]{A} announced almost sure global existence for $N$ Newtonian bodies in $d\ge2N-2$, including five bodies in $d\ge8$ and four in $d\ge6$. The announcement gives no proof. Albouy and Dullin \cite[Section~4]{AD} mention five bodies in dimension eight as an example of collision avoidance.

The four-body Newtonian case in $d\ge2$ was already known. It combines the noncollision results of Saari, Fleischer and Knauf discussed below with the collision theorem of Fleischer and Knauf \cite[Theorem~2.5]{FK}.

\paragraph{Proof idea.}
Outside a null set, an orbit ending in finite time spends a definite amount of weighted time near a close pair. Fix initial bounds and a time horizon. For large integers $v$ put $\ell=v^{-2/\alpha}$. Stop the orbit when a triple first has diameter at most $A\ell$ for a large constant $A$, or a pair's energy in its center-of-mass frame first drops to $-v^2$.

Almost every orbit ending within the horizon reaches a stop for all sufficiently large $v$. Time spent in a close triple or work needed to bind a pair supplies the lower bound on weighted time. Volume preservation then bounds the volume of these initial states by a constant times the weighted phase volume in \eqref{eq:occ}.

Group encounters by distance $D$ from the pair's center to another body or group center. Conservation of angular momentum saves volume through Lemma~\ref{lem:volume} when $Dv\ge1$. Evaluating \eqref{eq:count} at $D=\ell,1/v,v$ gives the three powers of $v$. Summing over scales costs $O(\log v)$, so the bound vanishes when all three exponents are negative.

\paragraph{Related results.}
Simon \cite[Problem~1A, p.~425]{S} asked for almost sure global Newtonian motion in three dimensions, in particular whether noncollision singularities have measure zero from five bodies onward. In that dimension Saari proved that collisions have measure zero \cite{SaI,SaII} and almost every four-body orbit is global \cite{Sa}. Fleischer and Knauf \cite[Theorem~2.5]{FK} extended the collision result to $0<\alpha<2$ in $d\ge2$.

In 2022 Quaschner \cite{QT} described the noncollision question in $d\ge2$ as settled for four bodies and open for more. Quaschner \cite[Section~1]{Q} credits Saari \cite{Sa}, Fleischer \cite{F} ($0<\alpha<2$) and Knauf \cite{K} (asymptotic velocity, $d\ge3$). Quaschner treats escaping four-body subsystems under cluster assumptions \cite[Theorem~1]{Q} and proves a null-set result under a mass restriction for five-body orbits of Xia type with one body shuttling between two pairs \cite{QX}.

We follow the AI-generated, Lean-checked preprint submitted by Tanaka \cite[Theorem~1.1 and Section~9]{T} in estimating time spent in close encounters and their phase volume. Lemma~\ref{lem:volume} extends its angular momentum estimate, allowing a count for general $N,d,\alpha$.
Theorem~\ref{thm:main} misses the case $N=5,d=3,\alpha=1$ because the exponents are $(1,0,-2)$. Tanaka's preprint also traces encounters backward to restrict their directions. We omit that step.

Two concurrent AI-generated preprints sponsored by Ashish Bora report almost-everywhere global motion in centered phase space. On compact sets of collision-free initial states they bound the volume reaching high speeds in a fixed time interval.
For five bodies in three dimensions, \cite[Theorem~1.1]{Bfive} covers $0<\alpha<\alpha_\star\approx1.01693$, a range strictly containing Corollary~\ref{cor:five}'s $0<\alpha<10/11$.
For four bodies, \cite[Theorem~1.1]{Bfour} covers $0<\alpha<6/5$ in dimension two and $0<\alpha<4/3$ in dimension three.

In dimensions two and three, OpenAI \cite[Theorem~1.1]{O} reports almost sure global Newtonian motion for at most five bodies and positive volume of noncollision singularities for six or more.
For six Newtonian bodies in three dimensions, Cowgill fixes compact collision-free initial sets, a time horizon and uniform regularity bounds. Two events have measure zero. One requires uniformly isolated triple encounters at arbitrarily large speed scales with nondegenerate elliptic binaries on both sides \cite{C}. The other requires two successive forward flights with uniformly nondegenerate elliptic binaries \cite{CA}. On the same orbit, the speed and scaled flight-time parameters must exceed arbitrarily large thresholds together. The itinerary may vary with the scales.

In concurrent work, Chen \cite[Theorem~1.1]{Ch} proves that for $N\ge2$ Newtonian bodies in $d\ge2$, finite-time escape in either fixed time direction has empty interior. Assuming OpenAI's results, Chen deduces almost sure global existence through five bodies in dimensions two and three (Proposition~4.1). Corollary~\ref{cor:five} recovers the known four-body result without that assumption.

\section{Occupation time}
Let $v>1$ be the speed scale and $\ell=v^{-\sigma}$. Fix a time horizon $T_0$ and restrict the initial positions, momenta and $|H|$ to a bounded set. Constants may depend on these bounds, $T_0$, the masses, $d,N,\alpha$. Write $\lesssim$ for an inequality up to such a constant and $\asymp$ for two such inequalities. The center of mass and its momentum stay bounded up to $T_0$, as does the total angular momentum.

For a nonnegative Borel function $G$ on phase space, let $S_G$ be the set on which its integral along the forward orbit up to $T_0$ or the end of existence, whichever comes first, is at least one. Then
\begin{equation}\label{eq:occ}
 \vol(S_G)\le T_0\int G(q,p)\,dq\,dp .
\end{equation}
Indeed the smooth Hamiltonian flow at each fixed time is injective and volume preserving on its open domain of existence, by uniqueness and zero divergence. Extend the integrand by zero outside that domain and apply Tonelli's theorem. A finite endpoint requires arbitrarily small separations, since otherwise energy bounds the momenta and the solution extends.

\section{Angular momentum and phase volume}
A Jacobi coordinate for two groups is the difference of their centers of mass, with momentum their relative velocity times their reduced mass. Replacing two centers by this coordinate and their common center preserves phase volume, splits kinetic energy into the two corresponding terms and splits angular momentum into the sum of position wedged with momentum for each. These identities follow by substituting the mass-weighted average and the difference. We iterate this change of variables. Here $x\wedge p=xp^\top-px^\top$ and we use the Frobenius norm on matrices. A bivector is represented by an antisymmetric matrix.

For $k$ relative positions $X_i$ with bounds $R_i$ and momenta $P_i$ with common bound $V$ in $\R^d$, put
\[
 L=\sum_{i=1}^k X_i\wedge P_i,\qquad
 M=\prod_{i=1}^k (R_i V)^{\min(i,d)} .
\]
\begin{lemma}\label{lem:volume}
For positive radii $R_i,V$ and $H_0>0$, the region defined by
$|X_i|\le R_i$, $|P_i|\le V$ and $|L-a|\le H_0$ has volume at most
$C(d,k,H_0)M$, uniformly in the bivector $a$.
\end{lemma}
\begin{proof}
Fix the positions. Apply Gram--Schmidt to the first $\min(k,d)$ columns and complete the resulting orthonormal frame. The exceptional dependent columns form a null set. For $i<d$ let $b_i$ be the length of the component of $X_i$ perpendicular to the preceding columns. For $j>i$, the $(i,j)$ component of the angular momentum is
\[
 b_i(P_i)_j+\sum_{h>i}((X_h)_i(P_h)_j-(X_h)_j(P_h)_i).
\]
Consequently, given later momenta, the last $d-i$ coordinates of $P_i$ each range over an interval of length at most $2H_0/b_i$. Integrate $P_1,P_2,\ldots$ in that order. For $i<d$ the cost is at most $C V^i b_i^{-(d-i)}$, and for $i\ge d$ it is $C V^d$.

Now integrate positions in reverse order. At fixed earlier columns the parallel component of $X_i$ contributes at most $C R_i^{i-1}$ for $i<d$. Radial integration in the $d-i+1$ perpendicular dimensions cancels $b_i^{-(d-i)}$ exactly, leaving $\int_0^{R_i}db_i=R_i$. For $i\ge d$ use the full ball. Multiplication proves the bound, including the empty product.
\end{proof}

In dimension three with two vectors, taking the longer radius first recovers the dependence on radii and momentum in Tanaka \cite[Lemma~4.1(i)]{T} for fixed angular momentum tolerance. In dimensions two and three with $k\ge2$ and decreasing radii, the same bound follows by integrating the density in OpenAI \cite[Lemma~2.2]{O} over the ball of radius $H_0$ about $a$.

\section{Proof of Theorem~\ref{thm:main}}
We follow Tanaka \cite[Sections~2--4]{T} for \eqref{eq:occ}, approaches without a stop, short-time tracking and both stops, including the corrections $F_k$ in the derivation of \eqref{eq:tidal}. For the grouping of tight pairs and the count in \eqref{eq:count} we adapt its Propositions~5.1 and~5.2.

A matching is a set of disjoint pairs. A center is a grouped pair's center of mass or a singleton (an unpaired body). We single out one pair and measure from its center to another group's center. For triples that group contains a triple member outside the distinguished pair. For $t$ further pairs, $2t\le N-2$, so $t\le N-3=m$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a pair $i,j$ let $x=q_i-q_j$, $\mu=m_i m_j/(m_i+m_j)$, $p=\mu\dot x$ and
\[
 B_{ij}=|p|^2/(2\mu)-m_i m_j |x|^{-\alpha}.
\]
Let $T$ be the first time a triple has diameter at most $A\ell$ or some $B_{ij}\le-v^2$, where $A>100$ is a sufficiently large fixed constant. Initially require all triple diameters above $(A+20)\ell$ and all $B_{ij}>-v^2/2$. Every collision-free initial state meets these requirements eventually.

\paragraph{Control up to the stop.}
Call a pair tight if $r_{ij}<\ell$. Up to and including the stop the pairs within $42\ell$ are disjoint, since triple diameters are at least $A\ell$. Group pairs at either radius $\ell$ or $42\ell$. All ungrouped potential terms are $O(v^2)$. The energy left after these terms are removed is the sum of the grouped pair energies and the kinetic energies of the centers and singletons. Each pair energy is at least $-v^2$, so each is $O(v^2)$ in absolute value and each center or singleton has speed $O(v)$.

In any interval of length at most $\delta\ell/v$ before or up to the stop, every body moves by less than $10\ell$ from its starting point, for fixed sufficiently small $\delta>0$. Truncate at the first displacement of $10\ell$. Any two bodies that come within $\ell$ started within $21\ell$ and remain within $41\ell$ on the truncated interval. No body can have two such partners, by the initial triple separation on this interval. Between the first and last times the partners are within $\ell$, each body's displacement is at most $2\ell$ plus the path length of their center, whose speed is $O(v)$ by the larger grouping radius. Before the first and after the last contact it moves at speed $O(v)$. The total displacement is at most $(2+C\delta)\ell$, which rules out truncation. Subdivision up to $T_0$ now gives $|q_i|\lesssim v$.

\paragraph{Close pair volumes.}
We will single out one pair with $r=|x|\lesssim\ell$ and $|p|\lesssim r^{-\alpha/2}$. At fixed remaining Jacobi variables and fixed $x$, the bound on $|H|$ confines $|p|^2$ to an interval of bounded length. For the volume $W$ of these $(x,p)$ we get
\begin{equation}\label{eq:inner}
 W\le C\int_{(0,C\ell)}r^{d-1-\alpha(d-2)/2}\,dr
 \lesssim v^{-(\sigma-1)d-2}.
\end{equation}
This adapts the inner shell estimate of Tanaka \cite[Lemma~4.2(i)]{T} to other powers and dimensions under our pointwise momentum bound. For $d=3$, $\alpha=1$ both bounds give $O(v^{-5})$. With the same restriction on $r$ and bounded width for $|p|^2$, Tanaka only requires $r|p|\lesssim v^{-1}$, weaker than $|p|\lesssim r^{-1/2}$.
Indeed the radial momentum integral in squared radius has density proportional to $|p|^{d-2}$. For each further tight pair, $|B_{ij}|\lesssim v^2$ gives the same momentum bound with an interval of length $O(v^2)$. Even with weight $1+|p|/v$ its volume is
\[
 \lesssim v^2\int_{(0,\ell)} r^{d-1-\alpha(d-2)/2}(1+r^{-\alpha/2}/v)\,dr
 \lesssim v^{-(\sigma-1)d},
\]
since $d-\alpha(d-1)/2>0$. These latter restrictions involve just that pair.

For each fixed $v$, approaches to zero separation without a stop form a null set. Indeed a crossing of $[s,2s]$ for $2s<\ell$ takes at least $c s^{1+\alpha/2}$ by the pair energy bound. Its phase volume under the preceding bounds is $O_v(s^{d-\alpha(d-2)/2})$ by \eqref{eq:inner} with upper limit $2s$, summing over the finitely many matchings of other tight pairs. The center variables are bounded at fixed $v$. Dividing by the crossing time in \eqref{eq:occ} gives $O_v(s^{(d-1)(1-\alpha/2)})$, tending to zero. An approach requires crossings for every sufficiently small dyadic $s$.

\paragraph{The cost of a stop.}
For a triple stop at time $T$, at least $\delta\ell/v$ has elapsed by the initial separation and displacement bounds. During the last such interval the triple has diameter at most $(A+20)\ell$. Thus integrating the rate $v/\ell$ there gives $\delta$.

For a binary stop, label the pair $1,2$ and let $a$ be the last time before $T$ with $B_{12}=-v^2/2$. Throughout $[a,T]$ we have $|x|\le (2m_1m_2)^{1/\alpha}\ell$. For each other body $k$ let $y_k$ be its position relative to the pair center and $d_k=|y_k|$. By taking $A$ large, the triple bound implies $d_k\ge A\ell/2$. Write $F_k(x,y_k)$ for the potential of $k$ with the pair minus its potential with the pair merged at its center. In the Taylor expansion in $x$, the constant cancels by subtraction and the linear term by the center-of-mass identity. Homogeneity bounds the second derivatives and their $y_k$ derivatives, giving
\[
 |F_k|\lesssim |x|^2 d_k^{-\alpha-2},\qquad
 |\nabla_y F_k|\lesssim |x|^2 d_k^{-\alpha-3}.
\]
Hamilton's equations give $\dot B_{12}=-\dot x\cdot\sum_k\nabla_x F_k$. Hence
$\frac{d}{dt}(B_{12}+\sum_k F_k)=\sum_k\nabla_y F_k\cdot\dot y_k$.
Increasing the fixed constant $A$ if necessary, we have $\sum_k |F_k|\le C A^{-\alpha-2}v^2\le v^2/8$, with $C$ independent of $A$. The change of $B_{12}$ has magnitude $v^2/2$, so
\begin{equation}\label{eq:tidal}
 1\lesssim\int_a^T v^{-2-2\sigma}\sum_k d_k^{-\alpha-3}|\dot y_k|\,dt .
\end{equation}

\paragraph{Counting both kinds of stop.}
For \eqref{eq:tidal} take the stopping pair as distinguished pair. Neither member can be tight with another body. Use $k$ itself as second center if it is unpaired, and its pair's center of mass otherwise. Its distance from the distinguished center is comparable to $d_k$, and $|\dot y_k|\lesssim v+|p'|$, where $p'$ is the internal momentum of that second pair, zero for a singleton. The distinguished center has speed $O(v)$ even when its members are unpaired at the grouping radius.

For the triple interval, distinguish any tight pair meeting the triple. Choose a remaining triple member and use its group center as second center. If no tight pair meets the triple, distinguish two of its members and use the third as second center. In either case the centers are within $C\ell$. In both types of stop the distinguished pair satisfies the hypotheses of \eqref{eq:inner}, by the pair energy bound or the singleton speed bound. Its internal angular momentum, like that of each further tight pair, is $O(\ell^{1-\alpha/2})=O(1)$.

Suppose there are $t$ further tight pairs. Among the $N-2-t$ relative Jacobi coordinates of the centers use one, $(y,p_y)$, between the two chosen centers. There are $m-t$ others. All center coordinates and momenta are $O(v)$ and their total angular momentum about the center of mass is bounded, by subtraction of the internal terms.

Use dyadic shells $D\le |y|<2D$ from $D\asymp\ell$ to $D\asymp v$ for binaries and one ball $|y|\le C\ell$ with $D=\ell$ for triples. For each choice of labels and matching use rate $v/\ell$ for the triple ball. For each binary shell use rate
\[
 v^{-1-2\sigma}D^{-\alpha-3}(1+|p'|/v) .
\]
Let $j$ index labels and matchings. Write $R_{j,D}$ for each rate and $U_{j,D}$ for its ball or shell with the stated bounds on the distinguished pair, other tight pairs and centers, including bounded $|H|$, center of mass position and total momentum. Put
\[
 G_v(q,p)=\sum_{j,D}R_{j,D}(q,p)\,\mathbf 1_{U_{j,D}}(q,p).
\]
At $D=\ell$ the binary rate without the momentum weight equals $v/\ell$. Thus every stop under consideration gives a time integral of $G_v$ at least $c$ for some fixed $c>0$.

Integrate the distinguished pair first by \eqref{eq:inner}, then the other internal coordinates with the weighted estimate. For $Dv\le1$ integrate the $m-t$ outer vectors by Lemma~\ref{lem:volume} at fixed $(y,p_y)$, then use the full volume $O((Dv)^d)$ for that pair. For $Dv\ge1$ apply the lemma with $y$ last. Its factor is at most $C(Dv)^g$ since $\min(m-t+1,d)\le g$. As $E_{m-t}\le E_m$, the contribution at scale $D$ is bounded by
\begin{equation}\label{eq:count}
 C v^{-(\sigma-1)d-2+2E_m} v^{-1-2\sigma} D^{-\alpha-3}
 \begin{cases}
 (Dv)^d & Dv\le1,\\
 (Dv)^g & Dv\ge1 .
 \end{cases}
\end{equation}
On either side of $1/v$ this is a power of $D$. Substitution of $\ell,1/v,v$ gives respectively $v^{e_1},v^{e_2},v^{e_3}$ up to constants. Summing $O(\log v)$ scales gives $\int G_v\to0$.

By \eqref{eq:occ} applied to $G_v/c$, the volume of $S_{G_v/c}$ tends to zero. Outside the countable union of the exceptional sets for integer $v$, every initial state within our bounds whose solution ends by $T_0$ belongs to $S_{G_v/c}$ for all sufficiently large integers $v$. Fatou's lemma, countable exhaustion by initial bounds and horizons, and reversal of momenta prove the theorem.
\end{proof}

\section{Verification and reproducibility}
Lean~4 with Mathlib checks the three numbered statements using only Lean's three standard axioms. Theorem~\ref{thm:main} is \texttt{NBody.almost\_every\_motion\_global}, Lemma~\ref{lem:volume} is \texttt{NBody.volume\_bound} and Corollary~\ref{cor:five} is \texttt{NBody.corollary\_one}. In the theorem, \texttt{GlobalSolution} requires distinct positions at every real time. The formal proof uses an orthonormal basis adapted to the close pairs in place of Jacobi coordinates. For the lemma Lean uses the Frobenius norm and induction on dimension.

The \href{https://doi.org/10.5281/zenodo.25876099}{version~1 archive (10.5281/zenodo.25876099)} contains the original proofs of Theorem~\ref{thm:main} and Lemma~\ref{lem:volume} and the arithmetic check. The \href{https://github.com/6/clank-lab/tree/global-n-body-orbits-v2/results/global-n-body-orbits}{version~2 bundle} adds the proof of Corollary~\ref{cor:five} in \path{lean/NBody/Corollary.lean}. In its \texttt{lean} folder run \texttt{lake exe cache get} then \texttt{lake build}. The Lean README maps statements to code. The bundle README explains the PDF build and \texttt{checks/ranges.py}, an arithmetic check on examples of \eqref{eq:count}. More than half the Lean files adapt \href{https://github.com/tomato414941/truth-mines/tree/9f9652c82d9f9f5f19ca53dad8251969f47bb5d0/TruthMines/FiveBody}{Tanaka's proof in \texttt{truth-mines}}.

\end{document}